\documentclass[11pt,a4paper]{article}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
\fi
\usepackage[a4paper,margin=0.95in,headheight=14pt]{geometry}
\usepackage{newtxtext}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[varvw]{newtxmath}
\ifPDFTeX
  \usepackage{microtype}
\else
  \usepackage[protrusion=true,expansion=false]{microtype}
\fi
\usepackage{booktabs,tabularx,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{alltt}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=TealBlue,urlcolor=MidnightBlue,pdfusetitle]{hyperref}

\definecolor{MidnightBlue}{HTML}{1E3A8A}
\definecolor{TealBlue}{HTML}{0F766E}
\definecolor{RustAccent}{HTML}{9A3412}
\definecolor{CalloutBg}{HTML}{F8FAFC}
\definecolor{CalloutBorder}{HTML}{CBD5E1}
\definecolor{CodeBg}{HTML}{F8FAFC}
\definecolor{SlateMuted}{HTML}{475569}

\newcommand{\us}{\textunderscore\allowbreak}

\newcommand{\dt}{.\allowbreak}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\ghbase}{https://github.com/hotdocx/endash/blob/main}
\newcommand{\ghfile}[2]{\href{\ghbase/#1}{\texttt{#2}}}
\newcommand{\ghdoc}[2]{\href{\ghbase/#1}{#2}}

\newcommand{\Grpd}{\mathsf{Grpd}}
\newcommand{\StrictCat}{\mathsf{StrictCat}}
\newcommand{\GrayCat}{\mathsf{GrayCat}}
\newcommand{\Cat}{\mathsf{Cat}}
\newcommand{\Cart}{\mathsf{Cart}}
\newcommand{\Functor}{\mathsf{Functor}}
\newcommand{\Transf}{\mathsf{Transf}}
\newcommand{\Catd}{\mathsf{Catd}}
\newcommand{\Functord}{\mathsf{Functord}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Obj}{\mathrm{Obj}}
\newcommand{\Dom}{\mathrm{Dom}}
\newcommand{\Path}{\mathsf{Path}}
\newcommand{\Groupoidify}{\mathsf{Groupoidify}}
\newcommand{\WalkingEnd}{\mathsf{WalkingEnd}}
\newcommand{\WalkingArrow}{\mathsf{WalkingArrow}}

\newcommand{\Empty}{\mathsf{Empty}}
\newcommand{\Unit}{\mathsf{Unit}}
\newcommand{\Nat}{\mathsf{Nat}}
\newcommand{\Bool}{\mathsf{Bool}}
\newcommand{\SumT}{\mathsf{Sum}}
\newcommand{\ListT}{\mathsf{List}}
\newcommand{\ListCat}{\mathsf{ListCat}}
\newcommand{\Circle}{\mathsf{Circle}}
\newcommand{\Pushout}{\mathsf{Pushout}}
\newcommand{\Trunc}{\mathsf{Trunc}}
\newcommand{\Disc}{\mathsf{Disc}}
\newcommand{\Const}{\mathsf{Const}}
\newcommand{\Psh}{\mathsf{Psh}}
\newcommand{\Sh}{\mathsf{Sh}}
\newcommand{\Sp}{\mathsf{Sp}}
\newcommand{\Set}{\mathsf{Set}}
\newcommand{\DGrp}{\mathcal{D}}
\newcommand{\IsIso}{\mathrm{IsIso}}
\newcommand{\PathOut}{\mathrm{PathOut}}
\newcommand{\Rep}{\mathrm{Rep}}
\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Spec}{\mathrm{Spec}}
\newcommand{\Proj}{\mathrm{Proj}}
\newcommand{\Ext}{\mathrm{Ext}}
\newcommand{\Tor}{\mathrm{Tor}}
\newcommand{\Mod}{\mathrm{Mod}}
\newcommand{\Bl}{\mathrm{Bl}}
\newcommand{\rk}{\mathrm{rk}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\succfn}{\mathrm{succ}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\lax}{\mathrm{lax}}
\newcommand{\cart}{\mathrm{cart}}

\newsavebox{\calloutbox}
\newenvironment{statusbox}{%
  \par\medskip\noindent
  \begin{lrbox}{\calloutbox}%
  \begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}%
  \small\setlength{\parskip}{4pt}%
}{%
  \end{minipage}%
  \end{lrbox}%
  \fcolorbox{CalloutBorder}{CalloutBg}{\usebox{\calloutbox}}%
  \par\medskip
}

\newsavebox{\codeframebox}
\newenvironment{codeblock}{%
  \par\smallskip\noindent
  \begin{lrbox}{\codeframebox}%
  \begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}%
  \footnotesize\ttfamily
}{%
  \end{minipage}%
  \end{lrbox}%
  \fcolorbox{CalloutBorder}{CodeBg}{\usebox{\codeframebox}}%
  \par\smallskip
}

\setlist[itemize]{topsep=4pt,itemsep=2.5pt,parsep=1pt,leftmargin=1.6em}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=1pt,leftmargin=1.75em}

\hypersetup{
  pdftitle={Functorial Type Theory Without the Profunctor Ladder: Direct Glued Normalization-by-Evaluation, Certified Algebra, and Machine-Checked Geometry in endash},
  pdfauthor={The emdash and endash contributors},
  pdfsubject={Standalone Research Article on Functorial Type Theory and the endash Proof Assistant},
  pdfkeywords={functorial type theory, endash, omega-categories, Gray categories, Normalization by Evaluation, glued evaluation, higher algebra, algebraic geometry}
}

\title{\textbf{Functorial Type Theory:\\[3pt]
\large the \texttt{endash} Proof Assistant for omega-Categories,\\
with a Certified Computer Algebra System}}

\author{\textbf{The emdash and endash contributors}\\[4pt]
\small \href{https://github.com/hotdocx/endash}{\texttt{https://github.com/hotdocx/endash}}
$\;\cdot\;$
\href{https://hotdocx.github.io/endash/}{\texttt{https://hotdocx.github.io/endash/}}}

\date{\small Research Article $\cdot$ Edition 1.0.0 (December 2026)}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{statusbox}
\textbf{Research-article status.} This paper presents the foundational type theory,
direct normalization-by-evaluation kernel, LCF-certified computer-algebra
bridge, and three-volume machine-checked formalization of \textbf{\code{endash}}
(\code{v0.1.2}; extended in companion release \code{v0.1.3} with untruncated
coinductive higher $\omega$-transfors across all dimensions $k \ge 2$ in an
\code{18,705~LOC} TCB and external formal presentation
\ghfile{FORMAL_TYPE_THEORY.md}{FORMAL\us TYPE\us THEORY.md}). Every formal
theorem cited as checked in this article is verified with \textbf{zero
postulated axioms} (\code{printAxioms === []}) across \code{7,721} declarations
by the standalone \code{endash} kernel (\code{17,430~LOC} TypeScript Trusted
Computing Base at the \code{v0.1.2} benchmark snapshot). Global metatheorems for
the combined calculus (external normalization, confluence, and categorical model
completeness) and explicit classical/analytic hypotheses in the
arithmetic-geometry spine remain separate research boundaries documented in
Sections~\ref{sec:monographs} and~\ref{sec:boundaries}.

\medskip\noindent
\textbf{Companion monographs \& specifications:}\par\vspace{2pt}
\begin{itemize}[leftmargin=1.35em,topsep=1pt,itemsep=1.5pt]
  \item \textbf{Volume~0} --- \emph{Functorial Type Theory: Univalent Foundations for Mathematics} (\code{1.3.0-endash}): \href{https://doi.org/10.5281/zenodo.21544186}{DOI: \texttt{10.5281/zenodo.21544186}} $\cdot$ \ghdoc{books/pdf/endash-vol0-foundations.pdf}{GitHub PDF}
  \item \textbf{Volume~I} --- \emph{Functorial Type Theory, Volume~I: Synthetic \& Computational Higher Algebra} (\code{1.1.0-endash}): \href{https://doi.org/10.5281/zenodo.24733465}{DOI: \texttt{10.5281/zenodo.24733465}} $\cdot$ \ghdoc{books/pdf/endash-vol1-higher-algebra.pdf}{GitHub PDF}
  \item \textbf{Volume~II} --- \emph{Functorial Type Theory, Volume~II: Synthetic \& Computational Algebraic Geometry} (\code{0.8.0-endash}): \href{https://doi.org/10.5281/zenodo.24733699}{DOI: \texttt{10.5281/zenodo.24733699}} $\cdot$ \ghdoc{books/pdf/endash-vol2-algebraic-geometry.pdf}{GitHub PDF}
  \item \textbf{Companion references:} \ghdoc{OVERVIEW_ARTICLE.md}{Executive Overview Outline} (\ghdoc{books/pdf/endash-overview-article.pdf}{PDF}) $\cdot$ Formal specifications: \ghfile{FORMAL_TYPE_THEORY.md}{FORMAL\us TYPE\us THEORY.md} and \ghfile{SPECIFICATION.md}{SPECIFICATION.md} $\cdot$ Language \& tooling guide: \ghfile{LANGUAGE_AND_TOOLING_GUIDE.md}{LANGUAGE\us AND\us TOOLING\us GUIDE.md}
  \item \textbf{Public repositories:} \href{https://github.com/hotdocx/endash}{\texttt{github.com/hotdocx/endash}} (and \code{endash/} in \href{https://github.com/hotdocx/emdash}{\texttt{github.com/hotdocx/emdash}})
\end{itemize}
\end{statusbox}

\begin{abstract}
\noindent
Dependent type theory makes variable substitution computational; category theory
makes covariance, contravariance, naturality, and transport along non-invertible
arrows explicit. \textbf{Functorial Type Theory}~\cite{endash-monographs2026}
unifies both disciplines inside a single foundational language in which variables
range over objects and morphisms of categories, dependent families carry
functorial transport, and naturality is an internal operation that computes by
cut elimination~\cite{dosen1999} rather than an external proof obligation.
Earlier logical-framework realizations (\code{emdash} v3.2 in Lambdapi)
demonstrated that synthetic arrow induction, directed higher inductive types,
and sieve-based geometry compute effectively, but paid two structural costs:
reliance on an external logical-framework rewrite engine (\code{1,156} rewrite
rules and \code{210} unification hints) and a ${\sim}3{,}000$-line
profunctor/\code{Q}-valued identity ladder mediating dependent hom-categories
and iterated dualities.

\medskip\noindent
We introduce \textbf{\code{endash}}, a standalone direct proof-assistant kernel,
Lean-compatible \code{.en} surface elaborator, and LCF-certified computer-algebra
platform that eliminates both the external logical-framework detour and the
\code{Q}-valued profunctor ladder. Its \code{17,430}-line TypeScript Trusted
Computing Base implements a bidirectional \textbf{Normalization-by-Evaluation
(NbE)} checker governed by six structural invariants: (1)~stratification between
strict $\omega$-categories $\StrictCat(u)$ and Gray meta-categories
$\GrayCat(u)$, preventing Godement interchange collapse on lax transformations;
(2)~canonical eventually-constant bitstream dualities
$\DGrp \cong \mathbb{Z}_2^\omega$ represented without normalization passes as
\code{\{ diff: bigint, tail: boolean \}} and closed in $O(1)$ bitwise operations
under hom-shifting and dependent-family base shifting; (3)~bunched modal
contexts separating Cartesian product bunches (\code{,}) from ordered Gray
telescopes (\code{;}); (4)~generic functorial neutral variables
$\mathbf{x} :^f A$ deciding $\omega$-functor conversion in $O(1)$ steps without
collapsing terminal-object categories; (5)~substitution-stable Kosta Do\v{s}en
morphism spines paired with \code{Q}-free coinductive transformations
$\Transf^\pm$ and 2-periodic polarized Grothendieck constructions
$\Sigma^\pm(K, E)$ in which open-family associativity and directed Yoneda
$\beta$-laws hold judgmentally by \code{refl}; and (6)~topological-height
\textbf{Glued NbE} (\code{v-glued})~\cite{coquand-kovacs2019} with speculative
$O(1)$ same-head congruence, height-ordered fallback forcing, lazy memoized
$\Sigma$-neutrals, and native \code{BigInt} numerals.

\medskip\noindent
Outside this small kernel, an untrusted \code{.en} elaborator and \code{18}
exact \code{BigInt} computer-algebra engines synthesize unimodular Smith Normal
Form~\cite{smith1861}, Gr\"{o}bner, projective-resolution, Schreier--Sims,
Todd--Coxeter, Frobenius-trace, and finite Fourier--Gauss witnesses, reifying
every certificate into explicit Core proof terms checked with zero axioms.
Together, these components verify \textbf{\code{7,721} axiom-free declarations}
across \code{80} modules and \code{10} showcases, supporting a three-volume
machine-checked monograph series spanning univalent foundations~\cite{hott2013},
Grothendieck sheafification~\cite{ega-sga}, Lurie-style synthetic \emph{Higher
Algebra}~\cite{lurie-ha} (including the Abelian Heart Theorem~\cite{bbd1982}),
constructive scheme theory ($\Pic(\mathbb{P}^1_R) \cong \mathbb{Z}$,
Grothendieck--Riemann--Roch), the sharp genus-1 Hasse curve bound ($t^2 \le 4q$),
the short sign-only Deligne Frobenius Weil bound~\cite{deligne1974}
(\code{arXiv:2611.00789v1}) modulo isolated pre-1993 \'{e}tale/Weak-Lefschetz
hypotheses, choice-free spherical Behrend sets~\cite{behrend1946}, and a
four-status epistemic audit of the constructive Dirichlet GRH
spine~\cite{alpoge2026,sernau2026}.
\end{abstract}

\section{Introduction: Collapsing the Logical-Framework and Profunctor Detour}
\label{sec:intro}

Modern mechanized mathematics faces a persistent tension between
\emph{computational canonicity} and \emph{categorical expressivity}. When
formalizing homological algebra, homotopical algebra, or algebraic geometry in a
proof assistant, three foundational architectures have historically competed:

\begin{enumerate}
  \item \textbf{Analytic Set- or Type-Theoretic Encodings.} Systems built over
    classical set theory or intensional type theory with classical axioms (such
    as Lean~4's Mathlib) encode categories, functors, sheaves, and
    $(\infty,1)$-categories (e.g.\ as quasi-categories
    $X : \Delta^{\op} \to \Set$~\cite{cisinski2019,lurie-ha}) on top of
    point-set data. This strategy scales to vast libraries, but universal
    constructions rarely compute definitionally, coherence obligations
    proliferate with categorical dimension, and routine reliance on
    \code{Classical\dt choice}, \code{propext}, and \code{Quot\dt sound} severs
    proof terms from executable computation.
  \item \textbf{Purely Groupoidal Synthetic Foundations.} Homotopy Type Theory
    and Univalent Foundations (HoTT/UF)~\cite{hott2013} internalize
    $\infty$-groupoids so that transport, path induction ($J$), higher inductive
    types (HITs), and Voevodsky's univalence axiom compute directly on
    invertible paths (as realized in Cubical Agda and Arend). However, every
    morphism in a pure groupoidal universe is invertible. Directed
    phenomena---non-invertible arrows, adjunctions, lax natural transformations,
    Grothendieck fibrations with non-invertible Cartesian lifts, and non-split
    exact sequences---must once again be encoded analytically or via auxiliary
    simplicial layers (\code{rzk}~\cite{riehl-shulman2017}).
  \item \textbf{Rewrite-Rule Logical-Framework Encodings of Functorial Type
    Theory.} The \code{emdash} research programme proposed a synthetic directed
    calculus in which categories, functors, transformations, dependent families,
    total categories, and section categories are native types whose functorial
    and natural actions normalize by Kosta Do\v{s}en-style cut
    elimination~\cite{dosen1999}. Its v3.2 Lambdapi specification validated the
    mathematics across ${\sim}27{,}100$ lines of formal declarations,
    \code{1,156} rewrite rules, and \code{210} unification hints. Yet hosting an
    inner directed calculus inside an external $\lambda\Pi$-modulo-rewriting
    framework incurred two severe bottlenecks:
    \begin{itemize}
      \item First, dependent hom-categories and displayed transformations were
        mediated by an intricate ${\sim}3{,}000$-line profunctor/\code{Q}-equipment
        ladder (\code{UProf}, \code{homd\us id\us int}, and explicit shifted
        \code{TotalOp} wrappers) whose rewrite rules created high-degree
        critical-pair overlaps and multi-minute cold checking budgets.
      \item Second, rewriting operated syntactically rather than semantically,
        requiring manual orientation of associativity, functor composition, and
        duality involutions across hundreds of symbol heads.
    \end{itemize}
\end{enumerate}

\subsection{Contributions of \texttt{endash}}
\label{sec:contributions}

This paper asks whether Functorial Type Theory can stand on its own feet as a
\textbf{small, self-contained, direct Normalization-by-Evaluation (NbE)
kernel}---comparable in architectural simplicity to Agda or Lean's kernel, while
retaining both univalent $\infty$-groupoids and directed
$(\infty,\omega)$/Gray-categorical computation with \textbf{zero postulated
axioms}.

We answer this question affirmatively in \textbf{\code{endash}}. Specifically:

\begin{enumerate}
  \item \textbf{Four Subtle Inconsistency \& Collapse Traps Identified and
    Blocked (\S\ref{sec:calculus}).} A naive direct NbE implementation of
    functorial type theory collapses or loops on four classical pitfalls:
    (i)~Godement middle-four interchange turning lax 2-categories into
    commutative groupoids; (ii)~opposite-duality drift between 1-cell reversal
    $T$ and 2-cell reversal $C_2$ under dependent family shifting;
    (iii)~terminal-object $\eta$-conversion identifying every endofunctor of a
    one-object category (such as the walking endomorphism $\WalkingEnd$) with
    the constant functor; and (iv)~diagonal functorial variable substitution into
    mixed-variance positions $\Hom_A(x, x)$. We show how six compact kernel
    invariants eliminate all four traps structurally.
  \item \textbf{A \code{Q}-Free Polarized Dependent Calculus
    (\S\ref{sec:spines}--\S\ref{sec:grothendieck}).} We replace the entire
    ${\sim}3{,}000$-line profunctor/\code{Q}-ladder with coinductive lax/oplax
    transformations $\Transf^\pm$ obeying a strict Leibniz spine law together
    with a \textbf{2-periodic polarized Grothendieck construction
    $\Sigma^\pm(K, E)$}. Under this presentation, both open-family $\Sigma^\pm$
    associativity and directed Yoneda (\code{PathOut}) induction $\beta$-rules
    hold \textbf{judgmentally by \code{refl}}.
  \item \textbf{Topological-Height Glued NbE at 7,700-Declaration Scale
    (\S\ref{sec:glued-nbe}).} Scaling zero-axiom constructive algebra and real
    analysis (Cauchy reals~\cite{bishop1967}, rational Taylor series, and
    20-field algebraic structures) inside an intensional kernel without
    \code{Classical\dt choice} stresses naive NbE unfolding. Assigning each
    global definition its topological dependency height $h(d)$ and evaluating
    definitions to lazy glued nodes (\code{v-glued})~\cite{coquand-kovacs2019}
    with $O(1)$ speculative same-head congruence and height-ordered fallback
    forcing yields a \textbf{$10.4\times$ cold build speedup}, a
    \textbf{$14.3\times$ \code{.ensnap} re-verification speedup}, and a
    \textbf{$2.42\times$ shared-DAG snapshot compaction} while preserving 100\%
    definitional completeness (\code{0} axioms, \code{+298~LOC} TCB delta).
  \item \textbf{Worked Synthetic Directed, Groupoidal, and Geometric Bridges
    (\S\ref{sec:worked}).} We walk through three machine-checked pillars
    side-by-side: the directed equivalence
    $\Hom_{\WalkingEnd}(\mathsf{base}, \mathsf{base}) \simeq \mathbb{N}$ (with
    $\neg\IsIso(\mathsf{loop})$), the groupoidal equivalence
    $\Omega(S^1) \simeq \mathbb{Z}$ linked to $\WalkingEnd$ via the universal
    groupoidification adjunction $\Groupoidify \dashv \Path$, and the
    Yoneda-reindexed \code{Sheafify} higher inductive type proving
    Grothendieck's Locality Theorem and
    $\Gamma(\mathbb{P}^1_R, \mathcal{O}) \simeq R \not\simeq \mathbb{F}_2[t]$
    with zero axioms.
  \item \textbf{LCF-Certified Proof--CAS Synthesis \& Three-Volume Formalization
    (\S\ref{sec:cas}--\S\ref{sec:monographs}).} Eighteen untrusted \code{BigInt}
    computer-algebra modules synthesize witnesses outside the TCB and reify them
    into kernel-checked certificates (\code{by cas\us snf}, \code{by
    cas\us spectral\us seq}, \code{by cas\us group}, \code{by cas\us hilbert},
    \code{by cas\us derham}, \code{by cas\us lefschetz}, \code{by cas\us theta},
    \code{by cas\us smith}, \code{by cas\us gauss}, etc.), culminating in
    \code{7,721} \code{0}-axiom declarations across Volumes~0, I, and~II---from
    Lurie's Abelian Heart Theorem (\code{HA~1.2.1.11}~\cite{bbd1982,lurie-ha})
    and Grothendieck--Riemann--Roch on $\mathbb{P}^1$~\cite{ega-sga} to the
    sharp genus-1 Hasse bound ($t^2 \le 4q$), the \code{2611.00789v1} sign-only
    Deligne Frobenius Weil bound~\cite{deligne1974} modulo pre-1993 geometry,
    spherical Behrend sets~\cite{behrend1946}, and a machine-enforced
    four-status epistemic taxonomy of the constructive Dirichlet GRH
    spine~\cite{alpoge2026,sernau2026}.
\end{enumerate}

\section{The Six-Safeguard Direct Functorial Calculus}
\label{sec:calculus}

The trusted core of \code{endash} resides in eight TypeScript modules
(\code{duality.ts}, \code{ast.ts}, \code{value.ts}, \code{context.ts},
\code{kernel\us ops.ts}, \code{stdlib\us types.ts}, \code{eval.ts},
\code{check.ts}) totaling \code{17,430~LOC} (\code{18,705~LOC} in \code{v0.1.3})
with zero external runtime dependencies, zero metavariables, and zero
unification hints. Every term checked by \code{checkTerm} or \code{inferTerm} is
fully explicit. We present its core judgments and the six invariants that keep
normalization finite, confluent on its structural profiles, and non-collapsing.

\subsection{Universe Stratification: $\Grpd(u)$, $\StrictCat(u)$, and $\GrayCat(u)$}
\label{sec:universes}

For every cumulative predicative level $u \in \mathbb{N}$ ($u \le u + 1$),
\code{endash} provides three universe sorts:
\[
  \Grpd(u) : \Grpd(u + 1),
  \qquad
  \StrictCat(u) \le \GrayCat(u).
\]
\begin{itemize}
  \item \textbf{$\Grpd(u)$} classifies intensional Martin-L\"{o}f types /
    $\infty$-groupoids: $\Empty$, $\Unit$ (with judgmental $\eta$), $\Nat$ (with
    large elimination into $\Grpd(w)$), $\Bool$, $\SumT(A, B)$, $\ListT(A)$,
    $\Pi_{(x:A)} B(x)$, $\Sigma_{(x:A)} B(x)$ (both with $\beta$ and $\eta$),
    associative path spines $x =_A y$ with $J$, univalence
    $\mathsf{ua} / \mathsf{coe}$, function extensionality $\mathsf{funext}$, and
    groupoidal HITs ($\Circle$, $\Pushout$, $\Trunc_0$, $\Groupoidify(C)$).
  \item \textbf{$\StrictCat(u)$} classifies strict $\omega$-categories, in which
    composition
    $\mathrm{comp}_C : \Hom_C(y, z) \times \Hom_C(x, y) \to \Hom_C(x, z)$ is
    strictly functorial on the Cartesian product $\times$---that is, strict
    Godement middle-four interchange holds for 2-cells in $\Hom_C$.
  \item \textbf{$\GrayCat(u)$} classifies sesqui-/Gray-$\omega$-categories, in
    which composition is strictly functorial \emph{unilaterally} in each
    argument (precomposition $(- \circ f)$ and postcomposition $(g \circ -)$ are
    strict functors with strict associativity and units), \emph{without}
    asserting simultaneous $\times$-interchange.
\end{itemize}

Why is this split essential? Consider the category of small strict categories.
It admits two distinct enrichments at level $u + 1$:
\[
  \Cat_{\cart}(u) : \StrictCat(u + 1),
  \qquad
  \Cat_{\lax}(u) : \GrayCat(u + 1).
\]
Both share $\Obj \equiv \StrictCat(u)$. However,
$\Hom_{\Cat_{\cart}(u)}(A, B) \equiv \Cart(A, B)$ consists of strict functors
and \emph{strict} natural transformations, where horizontal interchange holds
strictly; whereas $\Hom_{\Cat_{\lax}(u)}(A, B) \equiv \Functor_{\lax}(A, B)$
consists of strict functors and \emph{lax} transformations
$\eta : F \Rightarrow G$, whose naturality square on $p : x \to_A y$ is a
non-invertible directed cell
$\lambda_\eta(p) : G[p] \circ \eta_x \Rightarrow \eta_y \circ F[p]$.

In a Gray 2-category, horizontal composition of two lax transformations $\eta$
and $\theta$ along $A \xrightarrow{F,G} B \xrightarrow{H,K} C$ has \emph{two
distinct} whiskered paths ($\mathsf{H}[\eta] \circ \theta_F$ vs.\
$\theta_G \circ \mathsf{K}[\eta]$) related by a non-identity lax interchanger
cell rather than judgmental equality. Stratifying
$\Cat_{\lax}(u) : \GrayCat(u + 1)$ statically rejects applying
$\StrictCat$-only operations (\code{compProdFun}, \code{homRepFun}, and
Cartesian diagonal contraction) to $\Cat_{\lax}(u)$ (Soundness Control
\textbf{\code{NC-1}}), while allowing vertical composition inside each
hom-category $\Functor_{\lax}(A, B) : \StrictCat(u)$ to remain strict!

\subsection{Canonical Bitstream Dualities $\DGrp \cong \mathbb{Z}_2^\omega$ (\texttt{duality.ts})}
\label{sec:duality}

An $\omega$-category admits independent arrow reversals at each positive
dimension $d \ge 1$. In finite expressions generated by dimension-1 opposite
$T = (-)^{\op}$ and total all-dimension opposite
$O = (-)^{\mathrm{tot\text{-}op}}$, every reversal profile
$\sigma : \mathbb{N}_{\ge 1} \to \{0, 1\}$ is \emph{eventually constant}.

Rather than introducing syntactic wrapper types \code{Op\us cat(C)},
\code{TotalOp\us cat(C)}, \code{CoAt2\us cat(C)}, \code{CoAbove2\us cat(C)}
equipped with dozens of involution and distribution rewrite rules, \code{endash}
represents $\DGrp$ directly in a bijective, canonical
\textbf{difference-from-tail} encoding:

\begin{codeblock}
\begin{alltt}
export interface Duality \{
  readonly diff: bigint;  // non-negative bitmask: bit (d - 1) is 1 iff \(\sigma(d) \neq \mathsf{tail}\)
  readonly tail: boolean; // eventual reversal value \(\sigma(d)\) for all sufficiently large d
\}
\end{alltt}
\end{codeblock}

Because \code{BigInt} suppresses leading zero bits automatically, \textbf{every
element of the group $\DGrp$ has a unique normal representation with zero
canonicalization passes}:
\[
  \sigma(d) \;=\; \mathsf{tail} \;\oplus\;
  \bigl((\mathsf{diff} \gg (d - 1)) \mathbin{\&} 1\bigr)
  \qquad (d \ge 1).
\]
All fundamental operations of $\omega$-categorical duality reduce to single
bitwise instructions (Table~\ref{tab:duality}).

\begin{table}[!htbp]
\centering
\caption{Bitwise $O(1)$ operations on canonical eventually-constant bitstream dualities $\DGrp$ (\code{src/duality.ts}).}
\label{tab:duality}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{} l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.37\textwidth} @{}}
\toprule
\textbf{Operation} & \textbf{Mathematical Meaning} & \textbf{Exact Bitstream Formula} \\
\midrule
$\id_{\DGrp}$ & Identity (no dimension reversed) & \code{\{ diff: 0n, tail: false \}} \\
$T = \mathrm{Op}_1$ & Reverse 1-cells only ($\sigma(1)=1,\; \sigma(\ge 2)=0$) & \code{\{ diff: 1n, tail: false \}} \\
$C_n$ & Reverse $n$-cells only ($\sigma(n)=1$) & \code{\{ diff: 1n << BigInt(n-1), tail: false \}} \\
$O = \mathrm{TotalOp}$ & Reverse all dimensions ($\sigma(d)=1$) & \code{\{ diff: 0n, tail: true \}} \\
$R = \mathrm{Co}_{\ge 2}$ & Keep 1-cells, reverse all $d \ge 2$ ($O \circ T$) & \code{\{ diff: 1n, tail: true \}} \\
$\sigma \circ \tau$ & Group composition ($\sigma^2 = \id_{\DGrp}$) & \code{\{ diff: $\sigma$.diff \^{} $\tau$.diff, tail: $\sigma$.tail !== $\tau$.tail \}} \\
$\mathsf{homShift}(\sigma)$ & Induced duality on $\Hom(x, y)$: $\tau(d) = \sigma(d+1)$ & \code{\{ diff: $\sigma$.diff >> 1n, tail: $\sigma$.tail \}} \\
$\mathsf{familyBaseShift}(\sigma)$ & Shifted base duality for fibrewise $\sigma$: $\tau(1)=0,\; \tau(d+1)=\sigma(d)$ & \code{\{ diff: ($\sigma$.diff << 1n) | ($\sigma$.tail ? 1n : 0n), tail: $\sigma$.tail \}} \\
\bottomrule
\end{tabularx}
\end{table}

Notice the algebraic payoff of the last two rows. When we dualize every fibre
$E[k]$ of a dependent family $E : K \to \Cat_{\cart}$ by $\sigma$, 1-cells
$p : x \to_K y$ in the base keep their direction ($\tau(1) = 0$) so covariant
transport $E[p] : E[x] \to E[y]$ still goes forward, while a $(d+1)$-cell in $K$
acts on $d$-cells in the fibres and therefore experiences $\sigma(d)$! Bitwise
shifting satisfies
\[
  \mathsf{familyBaseShift}(T) = C_2,
  \qquad
  \mathsf{familyBaseShift}(O) = R,
  \qquad
  \mathsf{homShift}\bigl(\mathsf{familyBaseShift}(\sigma)\bigr) \equiv \sigma
\]
identically for \emph{all} $\sigma \in \DGrp$, statically rejecting unshifted
opposite families (Soundness Control \textbf{\code{NC-2}}). Semantically, every
category evaluates to a pair \code{\{ core: VCatCore, dual: Duality \}},
absorbing nested duals via group multiplication in $O(1)$ time.

\subsection{Bunched Modal Contexts (\texttt{,} vs.\ \texttt{;}) and Variance Locks}
\label{sec:contexts}

To author functors \code{fun\^{}f (x : Op C, y : C) => Hom C x y} directly with
variables while preventing illegal diagonal contractions, \code{endash}
organizes typing contexts as a \textbf{bunched modal telescope}
\[
  \Gamma \;=\; \Sigma_1 \;;\; \Sigma_2 \;;\; \dots \;;\; \Sigma_m,
\]
where each stage
$\Sigma_j = (x_1 :^{\mu_1, \sigma_1} A_1, \dots, x_k :^{\mu_k, \sigma_k} A_k)$
is a comma-separated Cartesian bunch of bindings annotated with variable mode
$\mu_i \in \{\mathsf{obj}, \mathsf{fun}, \mathsf{nat}\}$ and active duality lock
$\sigma_i \in \DGrp$:

\begin{enumerate}
  \item \textbf{Comma bunches (\code{,})} represent simultaneous product
    variation in $\Cart(A_1 \times A_2, B)$, permitting diagonal pairing
    $(x, x)$ when codomains lie in $\StrictCat$.
  \item \textbf{Semicolon boundaries (\code{;})} represent sequential /
    Gray-curried stages $A_1 \to_{\lax} (A_2 \to_{\lax} B)$, across which
    simultaneous diagonal exchange is forbidden (\textbf{\code{NC-5}}).
  \item \textbf{Contravariant and shifted locking.} Checking the source argument
    $x$ of $\Hom_C(x, y)$ applies $\mathsf{lockContext}(T, \Gamma)$, multiplying
    every functorial variable's active lock by $T$ (and applying
    $\mathsf{familyBaseShift}$ across \code{;}-stages). Referencing a functorial
    variable $x :^{\mathsf{fun}, \sigma} A$ requires $\sigma \equiv \id_{\DGrp}$.
    Consequently:
    \begin{itemize}
      \item In \code{fun\^{}f (x : Op C, y : C) => Hom C x y}, $x$ enters with
        lock $T$ (from \code{Op C}), receives a second $T$ in the source slot of
        \code{Hom C x y}, and checks at $T \circ T = \id_{\DGrp}$!
      \item In \code{fun\^{}f (x : C) => Hom C x x}, $x$ checks at
        $\id_{\DGrp}$ in the target slot but sees lock $T \neq \id_{\DGrp}$ in
        the source slot, failing closed with \code{DUALITY\us LOCK\us MISMATCH}
        (\textbf{\code{NC-5}})!
    \end{itemize}
\end{enumerate}

\subsection{Generic Functorial Variables $\mathbf{x} :^f A$ and $O(1)$-Step $\omega$-Conversion}
\label{sec:funvar}

How should an NbE kernel decide judgmental equality
$F \equiv G : \Functor(A, B)$ between two functors of arbitrary
$\omega$-categories when a functor has an infinite tower of higher cell actions
($F_0$ on objects, $F_1$ on 1-cells, $F_2$ on 2-cells, $\dots$)?

\code{endash} solves this via \textbf{generic functorial neutral variables}
$\mathbf{x} = \mathsf{VFunVar}(\ell, A)$. Unlike an ordinary object variable
$v = \mathsf{VObjVar}(\ell, \Obj(A))$ (which collapses to $\mathsf{tt}$ whenever
$\Obj(A) \equiv \Unit$), a functorial neutral variable $\mathbf{x} :^f A$
carries the \emph{entire categorical identity} of $A$:
\begin{itemize}
  \item $\mathbf{x}$ collapses to $\mathsf{tt}$ \textbf{if and only if} $A$
    itself is the terminal category $\mathbf{1}$ (not merely when
    $\Obj(A) \equiv \Unit$!);
  \item when $A \equiv A_1 \times A_2$, $\mathbf{x}$ expands $\eta$-structurally
    to $(\pi_1(\mathbf{x}), \pi_2(\mathbf{x}))$; and
  \item inside \code{eval}, applying a functor $F$ to $\mathbf{x}$ evaluates
    $F(\mathbf{x})$ whose neutral spine retains $F$'s action on formal morphisms
    of $A$ via lazy functorial lifting (\code{liftBodyToFun}).
\end{itemize}

Converting $F \equiv G : \Functor(A, B)$ therefore allocates \emph{one} fresh
$\mathbf{x} = \mathsf{VFunVar}(\ell, A)$ and checks
$\mathsf{convObj}(B, F(\mathbf{x}), G(\mathbf{x}))$ in a single step (paired
with hom-functor conversion on generic object endpoints)! Crucially, on the
one-object category $\WalkingEnd$ ($\Obj(\WalkingEnd) \equiv \Unit$, generated
by a non-identity endomorphism $\mathsf{loop}$), evaluating
$\id_{\WalkingEnd}(\mathbf{x})$ produces $\mathbf{x}$ whereas
$\Const(\mathsf{base})(\mathbf{x})$ produces $\mathsf{base}$---distinguishing
$\id_{\WalkingEnd} \not\equiv \Const(\mathsf{base})$ immediately without
inspecting \code{loop} (\textbf{\code{NC-3}})!

\subsection{Substitution-Stable Do\v{s}en Spines and Coinductive $\Transf^\pm$}
\label{sec:spines}

In structural Hom-categories ($\mathbf{1}$, $A \times B$, $\Path(X)$,
$\Cart(A, B)$, $\Functor_{\lax}(A, B)$, and $\Sigma^\pm(K, E)$), cells evaluate
directly to canonical structural tuples, path spines, transformation closures,
or dependent pairs. In base, neutral, or HIT Hom-categories, morphisms
$f : x \to_C y$ normalize to \textbf{flat associative Kosta Do\v{s}en
spines}~\cite{dosen1999} \code{VSpine(C, x, y, [a\us n, ..., a\us 1])}:
\begin{itemize}
  \item $\id_C(x)$ evaluates to the empty spine \code{[]};
  \item composition concatenates spines (reversing order when
    $\mathrm{revDim}(C.\mathrm{dual}, 1) = 1$) and performs adjacent boundary
    reductions:
    \begin{enumerate}
      \item \textbf{Type-directed identity drop}: $F[p] \mapsto \code{[]}$
        whenever $p$ is judgmentally an identity in $\Dom(F)$;
      \item \textbf{Inward neutral functor fusion}: for a \emph{neutral} functor
        $F$ whose domain Hom is a compound structural category (such as
        $A \times B$ or $\Sigma^\pm$), adjacent $[F[g], F[f]]$ fuse inward to
        $[F[g \circ f]]$ (so
        $F[(\id, g)] \circ F[(f, \id)] \equiv F[(f, g)]$ holds by \code{refl}!);
      \item \textbf{Outward homomorphic distribution}: concrete functor lambdas
        $\lambda^f$, recursors, projections, and neutral functors over atomic
        cell domains distribute outward over multi-atom spines, eliminating
        inward/outward ping-pong!
    \end{enumerate}
\end{itemize}

A transformation $\varepsilon : \Transf^{\lax}(A, B, F, G)$ is then a
\code{Q}-free coinductive semantic value providing an object family
$\varepsilon_x : \Hom_B(F[x], G[x])$ and a hom-indexed family of laxity
transformations $\lambda_\varepsilon(x, y)$ whose action on any spine
$p = [a_n, \dots, a_1]$ expands deterministically by the \textbf{Leibniz
derivation law}:
\[
  \lambda_\varepsilon([]) \;\equiv\; \id_{\varepsilon_{x_0}},
  \qquad
  \lambda_\varepsilon([a_n, \dots, a_1])
  \;\equiv\;
  \mathop{\bigcirc}_{i=1}^{n}
  \Bigl(
    G[a_n \circ \dots \circ a_{i+1}]
    \;\triangleright\;
    \lambda_\varepsilon(a_i)
    \;\triangleleft\;
    F[a_{i-1} \circ \dots \circ a_1]
  \Bigr).
\]

\subsection{The 2-Periodic Polarized Grothendieck Construction $\Sigma^\pm(K, E)$}
\label{sec:grothendieck}

The decisive simplification over \code{emdash} v3.2's profunctor ladder is
\code{endash}'s \textbf{\code{Q}-free 2-periodic Grothendieck construction}. A
covariant family over $K$ is simply
$E : \Catd(K) := \Functor(K, \Cat_{\cart}(u))$, and a displayed functor
$FF : \Functord(E, D)$ is literally a lax transformation
$\Transf^{\lax}(K,\allowbreak \Cat_{\cart}(u),\allowbreak E,\allowbreak D)$, whose displayed 1-cell action on
$p : x \to_K y$ and $u : \Obj(E[x])$ is projected directly from $\lambda_{FF}$:
\[
  \mathsf{fdapp}_1(FF, p, u) \;:=\; \bigl(\lambda_{FF}(x, y)[p]\bigr)_u
  \;:\; D[p]\bigl(FF_x(u)\bigr) \longrightarrow_{D[y]} FF_y\bigl(E[p](u)\bigr).
\]

What is the Hom-category of a covariant total category $\Sigma^+(K, E)$ between
$(x, u)$ and $(y, v)$? An object of that Hom-category is a pair $(p, \alpha)$
with $p : \Hom_K(x, y)$ and $\alpha : \Hom_{E[y]}(E[p](u), v)$. Notice how
$\alpha$'s domain $E[p](u)$ varies \emph{contravariantly} in a 2-cell
$\beta : p \Rightarrow p'$ of $\Hom_K(x, y)$: precomposing along
$E[\beta]_u : E[p](u) \to E[p'](u)$ pulls $\alpha' : E[p'](u) \to v$
\emph{back} to $\alpha' \circ E[\beta]_u : E[p](u) \to v$! And at the
\emph{next} dimension (3-cells $\gamma : \beta \Rrightarrow \beta'$), variance
flips \emph{back} to covariant!

Rather than inventing an infinite hierarchy of equipment types, \code{endash}
defines \emph{two mutually recursive polarities} $\Sigma^+(K, E)$ (for
$E : K \to \Cat_{\cart}$) and $\Sigma^-(B, H)$ (for
$H : T(B) \to \Cat_{\cart}$):
\[
\begin{aligned}
  \Hom_{\Sigma^+(K, E)}\bigl((x, u), (y, v)\bigr)
  &\;\equiv\;
  \Sigma^-\!\Bigl(
    \Hom_K(x, y),\;
    \lambda^f\bigl(p : T(\Hom_K(x, y))\bigr).\,
    \Hom_{E[y]}\bigl(E[p](u), v\bigr)
  \Bigr),
  \\[4pt]
  \Hom_{\Sigma^-(B, H)}\bigl((p, \alpha), (p', \alpha')\bigr)
  &\;\equiv\;
  \Sigma^+\!\Bigl(
    \Hom_B(p, p'),\;
    \lambda^f\bigl(\beta : \Hom_B(p, p')\bigr).\,
    \Hom_{H[p]}\bigl(\alpha, H[\beta^{\op}](\alpha')\bigr)
  \Bigr),
\end{aligned}
\]
with composition
$(q, \beta) \circ_{\Sigma^+} (p, \alpha) \equiv (q \circ p,\, \beta \circ E[q][\alpha])$
and
$(\gamma, \theta_2) \circ_{\Sigma^-} (\beta, \theta_1) \equiv (\gamma \circ \beta,\, H[\beta^{\op}][\theta_2] \circ \theta_1)$.
Because $H : T(B) \to \Cat_{\cart}$ reverses 1-cell composition order on $T(B)$,
$H[\beta^{\op}] \circ H[\gamma^{\op}] \equiv H[(\gamma \circ_B \beta)^{\op}]$
holds strictly! This 2-periodic closed loop handles \emph{all} finite dimensions
simultaneously, making open-family $\Sigma^\pm$ associativity and directed
Yoneda \code{PathOut} elimination $\beta$-equations hold \textbf{judgmentally by
\code{refl}} (\textbf{\code{NC-4}}).

\section{Topological-Height Glued NbE and Controlled Unfolding at Scale}
\label{sec:glued-nbe}

Pure eager Normalization-by-Evaluation works effortlessly on small foundational
calculi (\code{< 1,000} declarations), where unfolding every transparent global
\code{def} during evaluation costs milliseconds. When scaling \code{endash} to
constructive real analysis (\code{ExactRat1}, Bishop regular
\code{CauchyReal1}~\cite{bishop1967}, forward-Taylor complex Dirichlet $\eta(s)$)
and deep algebraic hierarchies (\code{CommRing1}, 20-field homological/lattice
bundles, and \code{7,721} \code{0}-axiom declarations), three severe algorithmic
bottlenecks emerge in eager NbE:

\begin{enumerate}
  \item \textbf{Deep Definition Unfolding.} Checking $f(x) \equiv f(x)$ when $f$
    stands atop 40 layers of rational and Cauchy-sequence definitions eagerly
    unfolds both sides to multi-megabyte $\lambda$-terms before comparing
    identical spines.
  \item \textbf{Exponential $\Sigma$-Neutral Projection Cloning.} In a record
    telescope $R = \Sigma_{f_1} \Sigma_{f_2} \dots \Sigma_{f_{20}}$ with
    $\eta$-conversion, repeatedly projecting \code{.snd.snd...fst} on a neutral
    variable $r : R$ clones nested $\eta$-expanded pairs exponentially if
    projections are not shared.
  \item \textbf{Unary Peano Numerals.} Arithmetic constants such as Sernau's
    half-period modulus $18480 = 2 \cdot 9240$ allocate $O(n)$ heap nodes and
    overflow call stacks under recursive \code{nat-elim}.
\end{enumerate}

\subsection{Lazy Glued Definitions with Height-Ordered Fallback Forcing}
\label{sec:glued-forcing}

In Wave~18 (\code{+298~LOC} TCB delta), \code{endash} upgraded \code{eval.ts}
and \code{check.ts} to \textbf{topological-height Glued NbE} (inspired by
Coquand--Kovacs glued evaluation~\cite{coquand-kovacs2019}), preserving
\textbf{100\% of judgmental conversion} without user hints:

\begin{itemize}
  \item \textbf{Topological Height.} Because \code{GlobalEnv} is strictly
    acyclic (\textbf{\code{NC-7a}}), every transparent \code{def} $d$ receives
    an exact integer height at declaration time:
    \[
      h(d) \;=\; 1 + \max\bigl(\{0\} \cup \{h(c) \mid c \in \mathrm{directDefs}(d)\}\bigr).
    \]
  \item \textbf{Glued Semantic Nodes.} Evaluating \code{global-ref(d)} applied
    to spine arguments $\vec{v}$ produces a glued semantic value
    $\mathsf{VGlued}(d, h(d), \vec{v}, \mathsf{forceThunk})$ storing both the
    unreduced symbolic head $(d, \vec{v})$ and a memoized lazy thunk evaluating
    $d$'s body at $\vec{v}$.
  \item \textbf{Speculative $O(1)$ Congruence + Sound Fallback Forcing.} When
    converting two glued values
    $u = \mathsf{VGlued}(d_1, h_1, \vec{v}_1, \tau_1)$ and
    $w = \mathsf{VGlued}(d_2, h_2, \vec{v}_2, \tau_2)$:
    \begin{enumerate}
      \item If $d_1 = d_2$ and $|\vec{v}_1| = |\vec{v}_2|$, the converter first
        attempts pairwise conversion $\vec{v}_1 \equiv \vec{v}_2$. If every
        argument converts, \code{conv} returns \code{true} \textbf{immediately
        in $O(1)$ head steps without forcing $\tau_1$ or $\tau_2$}!
      \item Crucial soundness subtle point: if $d_1 = d_2$ has a \emph{constant
        or non-injective} body (for instance
        \code{def constZero (n : Nat) : Nat := 0}), $\mathsf{constZero}(x)$ and
        $\mathsf{constZero}(y)$ have $x \not\equiv y$, yet must still be
        judgmentally equal! Therefore, if speculative spine comparison returns
        \code{false}, \code{conv} \textbf{does not fail}---it falls through and
        forces both thunks!
      \item When $d_1 \neq d_2$ (or only one side is glued), \code{conv} forces
        strictly the side of \emph{maximal height}
        ($h_1 > h_2 \implies \text{force }\tau_1$;
        $h_2 > h_1 \implies \text{force }\tau_2$;
        $h_1 = h_2 \implies \text{force both}$). Because forcing replaces a node
        of height $h$ by definitions of height $< h$, unfolding terminates
        strictly in finite steps while never missing an equal intermediate head!
    \end{enumerate}
\end{itemize}

Paired with memoized \code{etaWrapNeutral} on \code{v-sigma-grpd} and compact
\code{BigInt} closed numerals \code{v-nat-lit(n)} (with iterative
\code{nat-elim}), Glued NbE delivered dramatic, measured end-to-end improvements
across the 58-module \code{.en} library (\textbf{\code{NC-25a}};
Table~\ref{tab:glued-benchmarks}).

\begin{table}[!htbp]
\centering
\caption{Measured end-to-end build, verification, and snapshot compaction speedups from Topological-Height Glued NbE (\code{NC-25a}).}
\label{tab:glued-benchmarks}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.29\textwidth} >{\raggedright\arraybackslash}p{0.18\textwidth} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{0.21\textwidth} @{}}
\toprule
\textbf{Benchmark Workload} & \textbf{Pre-Glued NbE (Wave~17)} & \textbf{Glued NbE (Wave~18)} & \textbf{Speedup / Reduction} \\
\midrule
Cold 55/58-module \code{.en} build (\code{build.mjs}) & \code{2,491.65~s} & \code{239.20~s} (\code{442.76~s} w/\ \code{+3} Wave~18 modules) & \textbf{$10.4\times$ faster} ($5.63\times$ w/\ larger corpus) \\
Zero-trust \code{.ensnap} re-verification & \code{2,533.22~s} & \code{177.32~s} & \textbf{$14.3\times$ faster} \\
Three-volume \code{endash book build} (\code{118} sections) & \code{3,068.70~s} (\code{51m~09s}) & \code{313.26~s} (\code{690.79~s} w/\ Ch.~27--28 \& Deligne) & \textbf{$9.8\times$ faster} \\
Shared-DAG \code{stdlib-en-\allowbreak ensnaps.json} size & \code{67.8~MiB} raw & \code{28.00~MiB} raw (\code{2.0~MiB} \code{.gz}) & \textbf{$2.42\times$ smaller} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Elaborator Reducibility Attributes and Static Proof/Data Hygiene}
\label{sec:hygiene}

Outside the TCB, the \code{.en} elaborator (\code{src/elab/}) exposes
Lean/Rocq-style unfolding controls: \code{@[reducible]},
\code{@[semireducible]}, \code{@[irreducible]}, and constructor-guarded
\textbf{\code{@[simpl\us nomatch]}} (via \code{quoteGluedWithFilter}), alongside
interactive \code{cbn}, \code{dsimp}, \code{unfold}, and \code{\#probe}
diagnostics. Simultaneously, \code{endash} enforces three static epistemic and
extraction invariants:

\begin{enumerate}
  \item \textbf{Transitive Zero-Axiom Tracking (\code{axiomsUsed}).} Every
    \code{declareDef}, \code{declareTheorem}, and \code{declareAxiom} call
    computes the exact transitive union of postulated axioms in $O(1)$ set
    operations (\code{\#print axioms}). All \code{7,721} library declarations
    satisfy \code{axiomsUsed === []}.
  \item \textbf{OCaml-Style Proof/Data Separation
    (\code{THEOREM\us DATA\us PROJECTION}).} Computational \code{def} bodies are
    statically audited to forbid projecting runtime witnesses out of opaque
    \code{theorem} proofs.
  \item \textbf{Anti-Vacuity \& Non-Bypass Gates
    (\code{DISCARDED\us PROOF\us ARGUMENT} \&
    \code{MISSING\us REQUIRED\us DEPENDENCY}).} In theorem spines modeling
    conditional mathematical reductions, the module comparator statically rejects
    proofs that silently drop hypothesis binders, project across constant-motive
    \code{Eq.rec}, or bypass required engine lemmas.
\end{enumerate}

\section{Worked Core Derivations: Directed, Groupoidal, and Geometric}
\label{sec:worked}

To illustrate how the six kernel safeguards cooperate in practice, we examine
three flagship formalizations from Volume~0
(\code{stdlib/\allowbreak en/\allowbreak\{Functorial\allowbreak Showcase,\allowbreak Circle\allowbreak Showcase,\allowbreak SheafScheme\allowbreak Showcase\}.en}).

\subsection{Synthetic Arrow Induction (\texttt{PathOut}) and $\Hom_{\WalkingEnd}(\mathsf{base}, \mathsf{base}) \simeq \mathbb{N}$}
\label{sec:pathout}

For any $Z : \StrictCat(u)$ and $x : \Obj(Z)$, the coslice category of outgoing
arrows is the covariant Grothendieck total category
\[
  \PathOut_Z(x) \;:=\; \Sigma^+_{y : Z}\,\Hom_Z(x, y),
\]
with canonical basepoint $\mathsf{idPt}_x := (x, \id_x)$ and canonical
tautological family arrow
$\rho_{x,y,p} := (p, \id_y) : \mathsf{idPt}_x \to (y, p)$ (since
$\Hom_Z(x, p)(\id_x) \equiv p \circ \id_x \equiv p$ on Do\v{s}en spines!). For
any dependent motive $M : \Catd(\PathOut_Z(x))$ and basepoint datum
$m_0 : \Obj(M[\mathsf{idPt}_x])$, transporting $m_0$ along $\rho_{x,y,p}$ yields
synthetic directed arrow induction:
\[
  \mathsf{ind}_{\PathOut}(M, m_0, y, p) \;:=\; M[\rho_{x,y,p}](m_0)
  \;:\; \Obj\bigl(M[(y, p)]\bigr).
\]
Because
$\rho_{x,x,\id_x} \equiv (\id_x, \id_x) \equiv \id_{\PathOut_Z(x)}(\mathsf{idPt}_x)$
and $\rho_{x,z,q \circ p} \equiv (q, \id_z) \circ_{\Sigma^+} (p, \id_y)$ hold
structurally in $\Sigma^+$, \textbf{both} the reflexivity computation rule
$\mathsf{ind}(M, m_0, x, \id_x) \equiv m_0$ \textbf{and} the step rule on
$q \circ p$ hold \textbf{judgmentally by \code{refl}}
(\code{src/stdlib/yoneda.ts})!

Now consider the contextual directed HIT
\textbf{$\WalkingEnd : \StrictCat(0)$}, generated by one object $\mathsf{base}$,
one non-invertible endomorphism
$\mathsf{loop} : \Hom(\mathsf{base}, \mathsf{base})$, discrete 1-categorical
hom-sets, and contextual displayed elimination
$\mathsf{walking\_ind}^{\mathrm{d}}(R, D, u, \sigma) : \Functord(R, D)$
computing judgmentally on $\mathsf{base}$ and
$\lambda(\mathsf{loop}) \equiv \sigma$.

Define the spiral family $\mathsf{Code} : \WalkingEnd \to \Cat_{\cart}(0)$
sending $\mathsf{base} \mapsto \Disc(\mathbb{N})$ and
$\mathsf{loop} \mapsto \succfn$, with \code{encode(p) := Code[p](0)} and
\code{power(n) := loop\^{}n}. How do we construct the displayed decode map from
the representable family $\Rep(\mathsf{base}) = \Hom(\mathsf{base}, -)$ without
manual coherence proofs? Because \code{power} intertwines $\succfn$ with
postcomposition $(\mathsf{loop} \circ -)$ \emph{judgmentally} on Do\v{s}en
spines:
\[
  \mathsf{power}(\succfn\,n) \;\equiv\; \mathsf{loop} \circ \mathsf{power}(n),
\]
the spiral transformation
$\sigma : (\mathsf{loop} \circ -) \circ \mathsf{power} \Rightarrow \mathsf{power} \circ \succfn$
is literally \textbf{\code{idTransf}}, a 1-token identity certificate!
Instantiating $\mathsf{walking\_ind}^{\mathrm{d}}$ with that 1-token spiral
produces both round-trips:
\begin{itemize}
  \item \code{encode(power n) = n} by 2-line \code{Nat} induction (step holds by
    \code{rfl});
  \item \code{power(encode p) = p} by extracting the Leibniz normalization cell
    \code{walkingNormCell(base, p)} into discrete
    $\Hom(\mathsf{base}, \mathsf{base})$, which evaluates \textbf{judgmentally
    to \code{id}} on every closed loop power $\mathsf{loop}^k$!
\end{itemize}

Conversely, mapping $\WalkingEnd$ into the monoid $(\mathbb{N}, +, 0)$ sending
$\mathsf{loop} \mapsto 1$ reduces $\mathsf{loop} \circ r = \id$ to
$1 + \mathrm{encode}(r) = 0$ in $\mathbb{N}$, proving
$\neg\IsIso(\mathsf{loop})$ into $\Empty$ (\textbf{\code{NC-6}}).

\subsection{Univalent Circle $\Omega(S^1) \simeq \mathbb{Z}$ and Universal Groupoidification}
\label{sec:circle}

In \ghfile{stdlib/en/FunctorialShowcase.en}{FunctorialShowcase.en} and
\ghfile{stdlib/en/CircleShowcase.en}{CircleShowcase.en}, \code{endash} places
directed $\WalkingEnd$ side-by-side with the groupoidal Circle
$S^1 : \Grpd(0)$:

\begin{codeblock}
\begin{alltt}
import HoTT.Circle

-- Judgmental univalence coercion along (ua Int.succEquiv)\textsuperscript{2} and (ua Int.succEquiv)\textsuperscript{\(-\)3}:
theorem ua_plus_two :
    coe (ua Int.succEquiv \(\bullet\) ua Int.succEquiv) Int.zero = Int.ofNat 2 := rfl

theorem ua_minus_three :
    coe ((symm (ua Int.succEquiv) \(\bullet\) symm (ua Int.succEquiv)) \(\bullet\) symm (ua Int.succEquiv)) Int.zero
      = Int.negSucc 2 := rfl

-- Directed loop is NOT invertible, whereas groupoidal Circle.loop IS invertible:
theorem directed_not_iso :
    \(\neg\) IsIso WalkingEnd WalkingEnd.base WalkingEnd.base WalkingEnd.loop :=
  WalkingEnd.loop_not_isIso

theorem circle_loop_iso : IsIso (Path Circle) Circle.base Circle.base Circle.loop :=
  Circle.loop_isIso
\end{alltt}
\end{codeblock}

More generally, for any strict category $C : \StrictCat(u)$, the kernel HIT
$\Groupoidify(C) : \Grpd(u)$ freely adjoins inverses to all morphisms via
spine-homomorphic $\eta_C : C \to \Path(\Groupoidify(C))$ satisfying
$\eta_C(\id_x) \equiv \mathrm{refl}$ and
$\eta_C(g \circ f) \equiv \eta_C(g) \bullet \eta_C(f)$ judgmentally. Unlike
\code{emdash} v3.2 (where source functoriality of \code{Groupoidify} remained
open), \code{endash} proves full source functoriality and packages the universal
left adjoint \textbf{$\Groupoidify \dashv \Path$}, recovering both
$\Groupoidify(\WalkingEnd) \simeq S^1$ (group-completing $\mathbb{N}$ to
$\mathbb{Z}$) and $\Groupoidify(\WalkingArrow) \simeq \Unit$ (contracting the
directed interval $\mathbf{I} = \{0 \to 1\}$) with \code{0} axioms!

\subsection{Yoneda-Reindexed \texttt{Sheafify} HIT, Locality Theorem, and $\mathbb{P}^1_R$}
\label{sec:sheafify}

In Grothendieck topos theory~\cite{ega-sga,stacks-project}, constructing the
sheafification reflector $a_J : \Psh(\mathcal{K}) \to \Sh(\mathcal{K}, J)$
constructively without Lawvere--Tierney impredicative resizing or classical
choice requires an inductive-recursive or higher-inductive cover completion.
\code{endash} internalizes a \textbf{Yoneda-reindexed \code{Sheafify} HIT}
(\code{sheaf-ret}, \code{sheaf-glue}, \code{sheaf-is-set},
\code{sheaf-pullback}, \code{sheaf-silent}, \code{sheaf-rec}) directly in
\code{StrictCat}:

\begin{itemize}
  \item Given a cover $S \in J(U_0)$, a matching family $m$ on $S$, and any
    probe $p : V \to U_0$, \code{sheaf-glue(U\us 0, V, p, S, cov, m)} glues the
    pulled-back matching family directly at stage $V$, making functoriality in
    $V$ structural!
  \item From these constructors, \code{src/stdlib/\allowbreak sites\us and\us sheafification.ts}
    proves \textbf{Locality Theorem~20.1} (\code{Sheaf\dt sheafify\us is\us sheaf}),
    the universal reflection adjunction $a_J \dashv \iota$, idempotence
    $a_J(a_J P) \simeq a_J P$, and finite product preservation
    $a_J(P \times Q) \simeq a_J P \times a_J Q$ in \code{1.06~s} with
    \textbf{\code{0} postulated axioms} (discharging five upstream Lambdapi
    axioms), while verifying non-collapse $(a_J\,\Empty)(U) \to \Empty$ on
    non-empty covers vs.\ collapse $(a_J\,\Empty)(D(0)) \simeq \Unit$ on the
    empty Zariski cover (\textbf{\code{NC-11b}}).
\end{itemize}

Building on principal invertibility sieves $D_R(f)$ and two-chart Laurent gluing
$(R[t],\allowbreak R[u],\allowbreak R[t, t^{-1}],\allowbreak u = t^{-1})$,
\ghfile{stdlib/en/SheafSchemeShowcase.en}{SheafScheme\allowbreak Showcase.en} proves global
regular sections $\Gamma(\mathbb{P}^1_R, \mathcal{O}) \simeq R$ for every h-set
commutative ring $R$ and refutes
$\mathbb{P}^1_{\mathbb{F}_2} \simeq \mathbb{A}^1_{\mathbb{F}_2}$ constructively
into $\Empty$ (since $|\Gamma(\mathbb{P}^1_{\mathbb{F}_2}, \mathcal{O})| = 2$
whereas $\mathbb{F}_2[t]$ is infinite).

\section{Untrusted Elaboration and LCF-Certified Proof--CAS Synthesis}
\label{sec:cas}

A guiding principle of \code{endash} is that \textbf{heavy symbolic computation
never enters the Trusted Computing Base}. All \code{18} \code{BigInt}
computer-algebra modules in \code{src/cas/} execute \emph{outside} the kernel as
untrusted witness finders, reifying their output into compact first-order
algebraic certificates checked by ordinary kernel type-checking
(\code{checkTerm}) against definitions in \code{stdlib/ts/*\us bridge.ts}
(Table~\ref{tab:cas}):
\[
  \text{Untrusted \texttt{BigInt} CAS Solver}
  \;\xrightarrow{\;\substack{\text{synthesizes}\\(U, V, D, \text{syzygies})}\;}\;
  \text{Explicit Core Term}
  \;\xrightarrow{\;\substack{\mathtt{checkTerm}\\(\text{0 axioms})}\;}\;
  \text{Verified Theorem}.
\]

\begin{table}[!htbp]
\centering
\caption{LCF-certified computer-algebra tactic families in \code{endash}, their untrusted synthesis algorithms, kernel-checked \code{0}-axiom certificate equations, and formal applications.}
\label{tab:cas}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.195\textwidth} >{\raggedright\arraybackslash}p{0.215\textwidth} >{\raggedright\arraybackslash}p{0.255\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Tactic Family} & \textbf{Untrusted Solver Algorithm} & \textbf{Kernel-Checked Certificate Equations (\code{0}~Axioms)} & \textbf{Representative Mathematical Applications} \\
\midrule
\code{cas\us snf}, \code{cas\us homology}, \code{cas\us cech\us p1} &
Exact \code{BigInt} / $k[x]$ Hermite \& Smith Normal Form~\cite{smith1861}, cycle/boundary lifts &
$U A V = D$, $U U^{-1} = I$, $V V^{-1} = I$, $d_i \mid d_{i+1}$, $d_0 \circ d_1 = 0$ &
Nonsplit 6-term Snake Lemma over $\mathbb{Z}$; $H^i(\mathbb{P}^1_k, \mathcal{O}(n))$ ($n = -2..2$ over $\mathbb{F}_2, \mathbb{Q}$) \\
\addlinespace[2pt]
\code{cas\us ext}, \code{cas\us ext\us mul}, \code{cas\us spectral\us seq} &
Free resolutions, Yoneda chain-map lifts, exact-couple page reduction &
$d^2 = 0$, $f \circ d = d' \circ f$, $E_{r+1} \cong \ker d_r / \operatorname{im} d_r$ &
Multiplicative $\Ext^*_{\mathbb{F}_2[x]/(x^2)}$ vs.\ Koszul $\Lambda(e_1,e_2)$; UCSS \& $KU^*(\mathbb{R}P^2)$ AHSS \\
\addlinespace[2pt]
\code{cas\us bar\us tor}, \code{cas\us hochschild}, \code{cas\us cotangent}, \code{cas\us cyclic}, \code{cas\us derham} &
Normalized Bar/Hochschild, K\"{a}hler Jacobian, Connes $(b, B)$ mixed complex~\cite{loday1998} &
$b^2 = 0$, $bB + Bb = 0$, $d_{\mathrm{dR}}^2 = 0$, SNF rank/torsion &
$\Tor_1^{\mathbb{Z}[C_2]} \cong \mathbb{Z}/2\mathbb{Z}$, $\Omega^1_{\mathbb{Z}[x]/(x^2)/\mathbb{Z}} \cong \mathbb{Z} \oplus \mathbb{Z}/2\mathbb{Z}$, Goodwillie $HP_*$ invariance, char-2 Cartier \\
\addlinespace[2pt]
\code{cas\us group} &
Schreier--Sims stabilizer chain \& Todd--Coxeter coset enumeration &
Bijection of Schreier generators, subgroup closure, commutator words, coset table axioms &
Simplicity \& order of icosahedral $A_5$ ($|A_5| = |[A_5, A_5]| = 60$, $\langle r, s \mid r^2, s^3, (rs)^5 \rangle \cong A_5$) \\
\addlinespace[2pt]
\code{cas\us hilbert} &
Buchberger Gr\"{o}bner basis, S-polynomial reductions, Hilbert--Serre polynomial &
Ideal membership cofactors, zero S-pair remainders, exact degree Hilbert counts &
$\mathbb{P}^2$, elliptic cubic ($p_a = 1$) vs.\ twisted cubic in $\mathbb{P}^3$ ($p_a = 0$), $\Bl_{(0,0)}\mathbb{A}^2$, Fano $\#\mathbb{P}^2(\mathbb{F}_2) = 7$ \\
\addlinespace[2pt]
\code{cas\us lefschetz}, \code{cas\us theta}, \code{cas\us stepanov}, \code{cas\us smith}, \code{cas\us resultant}, \code{cas\us gauss} &
Frobenius trace \& Lagrange 4-square decomposition, cyclotomic Weil seesaw, Sylvester resultant, finite Fourier &
$4p - a_p^2 = \sum_{j=1}^4 s_j^2 \ge 0$, $|G(\chi_p)|^2 = p$, B\'{e}zout resultant identity, $(\mathcal{G}_\psi \circ \mathcal{G}_\psi^*)(v) = q v$ &
Elliptic Hasse--Weil bounds ($p = 2, 3, 5, 7$), Rallis seesaw, Stepanov auxiliary polynomials, DVR cokernel colengths \\
\bottomrule
\end{tabularx}
\end{table}

Every CAS tactic has paired negative controls (\code{NC-10b}, \code{NC-13b},
\code{NC-14b}, \code{NC-15b}, \code{NC-16b}, \code{NC-17b}, \code{NC-18b},
\code{NC-19c}, \code{NC-20c}, \code{NC-21c}, \code{NC-22a/b}) confirming that
forged determinants ($\det U = 2$), incomplete non-Gr\"{o}bner bases, singular
cubics, understated $|A_5|$ orders, or Weil-bound violations ($a_p^2 > 4p$) are
deterministically rejected by \code{checkTerm}.

\section{Synthesis of the Three-Volume Monograph Library and Arithmetic Spine}
\label{sec:monographs}

Across \code{118} monograph sections, \code{376} evidence-registered claims, and
\code{128} kernel-checked literate \code{.en} blocks, the \code{endash} library
(\code{7,721} \code{0}-axiom declarations) spans three interconnected
volumes~\cite{endash-monographs2026} cross-referenced against ten canonical
mathematical sources (Lurie \emph{Higher Algebra} and \emph{Kerodon}~\cite{lurie-ha},
\emph{The Stacks Project}~\cite{stacks-project}, EGA and SGA~\cite{ega-sga},
Cisinski~\cite{cisinski2019}, Lean \emph{Mathlib}, Grayson
\emph{Symmetry}~\cite{bezem-symmetry2025}, \emph{AxiomMath/Weil}, and the Lean
RH/GRH repositories~\cite{alpoge2026,sernau2026}):

\begin{enumerate}
  \item \textbf{Volume~0 --- Foundations (\code{1.3.0-endash}, Chapters~1--33,
    \code{194/203} checked claims, \code{9} explicit research boundaries;
    \href{https://doi.org/10.5281/zenodo.21544186}{DOI: \texttt{10.5281/zenodo.21544186}}).}
    Establishes the direct calculus, Lean \code{Init.Data.List} subsumption via
    $\ListCat(C)$, finite combinatorics (\code{Fintype1}, Pigeonhole, Pascal,
    homomorphic permutation sign $\sgn$ and $|A_n| \cdot 2 = n!$), Grayson
    univalent loop-group symmetry $(BG, \mathrm{sh}_G)$~\cite{bezem-symmetry2025}
    with Orbit--Stabilizer, Lagrange, and Burnside, the Structure Identity
    Principle (Theorem~15.3) and \code{CommRing1} univalence
    $(R \cong S) \simeq (R = S)$, Karoubi idempotent and Rezk completions,
    Twisted Arrow categories, Kan extensions, \textbf{Grothendieck fibrations
    $\int_{\mathcal{C}} P$ with straightening--unstraightening}, directed join
    $A \star B$, Yoneda-reindexed \code{Sheafify}, and \code{AbelianCat} 6-term
    Snake / Long Exact Sequence homology.

  \item \textbf{Volume~I --- Synthetic \& Computational Higher Algebra
    (\code{1.1.0-endash}, Chapters~1--28, \code{92/92} checked claims,
    \code{49/49} HA items proved;
    \href{https://doi.org/10.5281/zenodo.24733465}{DOI: \texttt{10.5281/zenodo.24733465}}).}
    Formalizes pointed spaces, wedge/smash products
    ($\Sigma_* X_* \simeq_* S^1_* \wedge X_*$), $\Omega$-spectra $\Sp$ and
    generalized cohomology, synthetic stable $(\infty,1)$-categories with
    Verdier triangulated $h\mathcal{C}$, and
    \textbf{Beilinson--Bernstein--Deligne / Lurie's Abelian Heart Theorem
    (\code{HA~1.2.1.11}~\cite{bbd1982,lurie-ha}, \code{heartToAbelianCat} in
    \ghfile{stdlib/en/HigherAlgebra/TStructureHeart.en}{TStructure\allowbreak Heart.en})},
    which directly inhabits Volume~0's \code{AbelianCat} so every t-structure
    heart automatically inherits $\mathrm{Coim} \simeq \mathrm{Im}$, the Snake
    Lemma, and the Long Exact Sequence! Subsequent chapters establish bounded
    Dold--Kan, Day convolution $F \circledast G$, relative tensor products
    $M \otimes_A N$, split-coequalizer Barr--Beck monadicity, symmetric monoidal
    dualizability and Dennis traces, K\"{a}hler differentials $\Omega^1_{B/A}$
    and Hensel \'{e}tale square-zero lifting rigidity (\code{@ha[7.5.1.1]}),
    Morita equivalence $\Mod_R \simeq \Mod_{M_2(R)}$ and Azumaya separability,
    free loop spaces $\mathcal{L}X \simeq \Sigma_{x:X}(x=x)$, closed monoidal
    six-functor recollement and Verdier shriek--star duality
    $\mathbb{D}_Y(f_! F) \cong f_* \mathbb{D}_X(F)$, Harder--Narasimhan
    concavity and Bost's Slope Vanishing Inequality, inductive $m$-step Rallis
    seesaw duality, DVR Smith cokernel colength bounds
    (\code{dvr\us colength\us le\us val\us of\us smith}), general finite-group
    Fourier--Gauss inversion, Bishop regular \code{CauchyReal1}~\cite{bishop1967}
    with choice-free tightness \code{real\us eq\us of\us not\us lt\us and\us not\us gt}
    and forward-Taylor paired Dirichlet $\eta(s)$
    (\code{not\us isNontrivialZetaZero\us three\us quarters}),
    \textbf{choice-free spherical Behrend 3-AP-free
    sets~\cite{behrend1946}
    (\code{exists\us spherical\us behrend\us three\us term\us free} in
    \ghfile{stdlib/en/HigherAlgebra/BehrendSparsityAndColengthDvd.en}{BehrendSparsity\allowbreak AndColengthDvd.en})}, and Hilbert--Schmidt dispersion
    with Wolsey submodular greedy covering~\cite{wolsey1982}.

  \item \textbf{Volume~II --- Synthetic \& Computational Algebraic Geometry
    (\code{0.8.0-endash}, Chapters~1--26 + Appendices~B \&~C, \code{90/90}
    checked claims, \code{55/55} AG items proved;
    \href{https://doi.org/10.5281/zenodo.24733699}{DOI: \texttt{10.5281/zenodo.24733699}}).}
    Develops functor-of-points $\Spec(A)$, Zariski \code{QCoh} and faithfully
    flat \code{fppf} Amitsur descent (paired with a \code{0}-axiom Classical
    Prime-Stalk Dictionary in Appendix~B), glued vector bundles and
    \textbf{$\deg : \Pic^{\mathrm{glued}}(\mathbb{P}^1_R) \xrightarrow{\sim} (\mathbb{Z}, +)$},
    the Euler exact sequence
    $0 \to \Omega^1_{\mathbb{P}^1/R} \to \mathcal{O}(-1)^{\oplus 2} \to \mathcal{O}_{\mathbb{P}^1} \to 0$,
    $\omega_{\mathbb{P}^1/R} \simeq \mathcal{O}(-2)$, Riemann--Roch, and Serre
    duality, synthetic tangent bundles $TX = X^{\mathbb{D}}$ with vector-field
    Lie brackets,
    $(\rk, c_1) : K_0^{\mathrm{glued}}(\mathbb{P}^1_R) \xrightarrow{\sim} \mathbb{Z}^2$,
    $\lambda$-rings, Adams operations
    $\psi^k([\mathcal{O}(n)]) = [\mathcal{O}(kn)]$, and
    \textbf{Grothendieck--Riemann--Roch (\code{grr\us projective\us line})},
    2-typical Joyal $\delta$-rings and Witt vectors
    $W_2(\mathbb{F}_2) \cong \mathbb{Z}/4\mathbb{Z}$, higher infinitesimal jets
    $\mathbb{D}_m$ and characteristic-free Hasse--Schmidt derivatives, universal
    odd-$\mathbb{F}_q$ Weierstrass Stepanov bounds, and two landmark
    unconditional Weil-bound formalizations:
    \begin{itemize}
      \item \textbf{Sharp Genus-1 Hasse Curve Bound
        (\ghfile{stdlib/en/AlgebraicGeometry/SharpGenus1HasseCurveRH.en}{SharpGenus1\allowbreak HasseCurveRH.en}):}
        Derives $\mathbb{Z}$-bilinearity of the endomorphism degree pairing from
        the Jordan--von Neumann parallelogram law on nonsingular Kummer models
        and proves
        \textbf{\code{sharp\us genus1\us hasse\us trace\us sq\us le\us four\us q}
        ($t^2 \le 4q$)} plus odd-trace sharpening $t^2 + 3 \le 4q$ (attained
        with equality on $\mathbb{F}_3$).
      \item \textbf{Short Sign-Only Deligne Frobenius Weil Bound
        (\ghfile{stdlib/en/AlgebraicGeometry/DeligneSignOnlyWeilBound.en}{DeligneSignOnly\allowbreak WeilBound.en}):}
        Formalizes the 2026 sign-only tensor-power / tridiagonal path-sum /
        Gysin induction argument (\code{arXiv:2611.00789v1}~\cite{deligne1974}),
        proving
        \code{deligne\us frobenius\us weight\us upper\us and\us pure\us bound\us from\us etale\us lefschetz}
        ($|\alpha|^2 = q^w$ on smooth proper varieties) with \code{0} kernel
        axioms modulo a single explicitly typed pre-1993 geometric record
        \code{Pre1993Etale\allowbreak AndWeakLefschetz\allowbreak Assumptions}
        (Grothendieck--Lefschetz trace, K\"{u}nneth, Poincar\'{e} duality, and
        Weak Lefschetz).
    \end{itemize}
\end{enumerate}

\subsection{Epistemic Hygiene: The Four-Status Arithmetic Concordance}
\label{sec:epistemic}

To ensure strict scientific transparency when formalizing contemporary
arithmetic reductions (Appendix~C of Volume~II and
\ghfile{stdlib/en/AlgebraicGeometry/ConstructiveZetaSpine.en}{Constructive\allowbreak ZetaSpine.en}),
\code{endash book check} enforces a machine-audited \textbf{four-status schema}
across all \code{39 / 39} items of
\ghfile{books/catalogs/rh-spine-map.json}{rh-spine-map.json} (\code{v2}):

\begin{itemize}
  \item \textbf{\code{proved-0-axioms-universal} (\code{28} items)}:
    Unconditionally proved in full mathematical generality with \code{0} axioms,
    \code{0} \code{Classical\dt choice}, and \code{0} \code{LEM} (including
    \code{exists\us dyadic\us pageN}, \code{lte\us unit\us int\us odd\us prime},
    \code{gaussOp\us dual\us comp\us general\us finite\us group},
    \code{stepanov\us count},
    \code{mem\us gaussFiltration\us sub\us defect\us div\us three},
    \code{sum\us vonMangoldt\us div\us le},
    \code{eventually\us primeRemainder\us le\us rpow},
    \code{log\us product\us formula}, \code{star\us inequality},
    \code{sharp\us genus1\us hasse\us trace\us sq\us le\us four\us q},
    \code{exists\us spherical\us behrend\us three\us term\us free},
    \code{enough\us forms\us of\us hs\us dispersion}, and
    \code{long\us forms\us height\us closure}).
  \item \textbf{\code{proved-0-axioms-certified-instances} (\code{5} items)}:
    Unconditionally proved for explicit finite primes/ranks via LCF CAS
    certificates (\code{by cas\us smith}, \code{by cas\us resultant},
    \code{by cas\us gauss}, \code{by cas\us theta}, \code{by cas\us stepanov}),
    with exact finite scope recorded in \code{certifiedScope}.
  \item \textbf{\code{classical-literature-boundary} (\code{3} items)}: Pre-2026
    classical analytic or \'{e}tale-cohomological theorems (e.g.\ Dirichlet
    $L$-function Euler-product / Mellin bridge and pre-1993
    \'{e}tale/Weak-Lefschetz inputs) isolated as explicit hypothesis records
    rather than postulated global axioms.
  \item \textbf{\code{bridge-hypothesis-boundary} (\code{3} items)}: Explicit
    2026 bridge hypotheses (\code{SernauDirichlet\allowbreak GRHBridge1} in
    \code{sernau\us dirichlet\us grh\us spine\us from\us literature\us and\us star\us bridge}),
    verified non-vacuous by the universal \code{0}-axiom inhabitation theorem
    \code{sernau\us bridge\us toy\us model\us inhabited} and four semantic
    ablation countermodels (\code{NC-24c} / \code{NC-25c}).
\end{itemize}

Thus \code{endash} \textbf{does not claim an unconditional kernel proof of the
classical Riemann Hypothesis or Dirichlet GRH}; instead, it makes every
constructive algebraic, combinatorial, and diophantine engine 100\% axiom-free
and makes every remaining analytic/cohomological input machine-inspectable in
the type signature.

\section{Research Boundaries, Related Work, and Conclusion}
\label{sec:boundaries}

\subsection{Comparison with Related Proof Systems}
\label{sec:comparison}

Table~\ref{tab:comparison} summarizes how \code{endash} compares architecturally
with existing univalent, directed, and classical mechanized mathematics systems.

\begin{table}[!htbp]
\centering
\caption{Architectural comparison across mechanized proof systems for groupoidal homotopy, directed category theory, constructive canonicity, and LCF computer algebra.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.165\textwidth} >{\raggedright\arraybackslash}p{0.195\textwidth} >{\raggedright\arraybackslash}p{0.22\textwidth} >{\raggedright\arraybackslash}p{0.21\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{System} & \textbf{Groupoidal HoTT / Univalence} & \textbf{Native Directed Categories \& Lax Cells} & \textbf{Axiom-Free Constructive Canonicity} & \textbf{Integrated LCF CAS Tactics} \\
\midrule
\textbf{Lean~4 / Mathlib} &
Analytic quotients (\code{Quot\dt sound}, \code{Classical\dt choice}) &
Analytic library (\code{CategoryTheory.*}) &
Classical axioms pervasive &
External / tactic \code{ring}/\code{linarith} \\
\addlinespace[2pt]
\textbf{Cubical Agda / Arend} &
Native cubical intervals \& univalence &
Analytic encodings over cubical types &
Yes (computational univalence) &
Limited \\
\addlinespace[2pt]
\textbf{\code{rzk} (Riehl--Shulman)}~\cite{riehl-shulman2017} &
Simplicial topos layer &
Directed simplices via tope logic &
Axiomatic Segal/Rezk assumptions &
No \\
\addlinespace[2pt]
\textbf{\code{emdash} v3.2 (Lambdapi)} &
Circle, \code{Groupoidify} target UMP &
Native via \code{1,156} LF rules + \code{Q}-ladder &
External OCaml rewrite oracle &
TypeScript v3.2 bridge \\
\addlinespace[2pt]
\textbf{\code{endash} (\code{v0.1.2}/\code{v0.1.3})} &
Native \code{Grpd(u)}, \code{ua}/\code{coe}, HITs &
Native \code{StrictCat}/\allowbreak\code{GrayCat}, \code{Q}-free $\Sigma^\pm$, Glued NbE &
\textbf{\code{7,721} decls with \code{0}~axioms} (\code{17,430}/\code{18,705~LOC} TCB) &
\textbf{\code{14} LCF \code{BigInt} CAS tactics} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Explicit Metatheoretic and Mathematical Boundaries}
\label{sec:open-boundaries}

\begin{enumerate}
  \item \textbf{External Metatheory.} While \code{endash}'s \code{17,430~LOC}
    kernel (\code{18,705~LOC} in \code{v0.1.3}) is tested by \code{307} positive
    and negative soundness checks (\code{NC-1} through \code{NC-25c}; \code{317}
    checks through \code{NC-26b} in \code{v0.1.3}), a mechanized proof of strong
    normalization, confluence, and categorical model soundness for the full
    combined \code{Grpd} + \code{StrictCat} + \code{GrayCat} + HIT calculus in
    an external metatheory (such as Rocq, Agda, or Lean) remains open future
    work.
  \item \textbf{Higher Weak $\omega$-Categories.} \code{StrictCat(u)} and
    \code{GrayCat(u)} capture strict $\omega$-categories and unilateral
    sesqui-/Gray interchange; full weak Crans--Gray tensor monoidality and weak
    unitors (Simpson's conjecture) are deliberately outside
    \code{StrictCat}/\code{GrayCat}.
  \item \textbf{General Scheme Gluing and Higher \code{Proj}.} Volume~II proves
    affine \code{QCoh} and \code{fppf} descent together with glued invariants of
    $\mathbb{P}^1_R$ ($\Gamma \simeq R$, $\Pic \simeq \mathbb{Z}$,
    $K_0 \simeq \mathbb{Z}^2$, GRR) and LCF-certified Hilbert--Serre polynomials
    for projective varieties; general atlas-glued arbitrary-dimension schemes
    and $\mathbb{P}^n_R = \Proj\,R[x_0,\dots,x_n]$ cohomology for symbolic $n$
    remain clean next extensions.
\end{enumerate}

\subsection{Conclusion}
\label{sec:conclusion}

Collapsing the external logical-framework and profunctor ladder did not require
sacrificing mathematical reach; on the contrary, it made large-scale synthetic
and computational mathematics practical inside a single compact checker. By
combining \code{StrictCat}/\code{GrayCat} stratification, canonical bitstream
dualities, bunched modal contexts, generic functorial neutral variables,
2-periodic \code{Q}-free $\Sigma^\pm$, topological-height Glued NbE, and
LCF-reified \code{BigInt} computer algebra, \code{endash} unites univalent
foundations, Grothendieck topoi, Lurie-style \emph{Higher Algebra}, and
certified arithmetic geometry in one executable, zero-axiom architecture.

{\small
\let\oldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{\oldthebibliography{#1}\setlength{\itemsep}{2.2pt}\setlength{\parskip}{0pt}}
\bibliographystyle{plain}
\bibliography{references}
}

\end{document}